\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,enumitem,tikz}
\usepackage{microtype}
\definecolor{ink}{HTML}{173750}
\definecolor{sea}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\newcommand{\Surname}{Carrubba}

\hypersetup{pdftitle={Computing the parity of pi(x) in O(x\string^(3/7) log x) operations, with values up to 10\string^32},pdfauthor={Giovanni \Surname}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\Z}{\mathbb Z}
\newcommand{\odd}{\mathrm{odd}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\setlist{nosep,leftmargin=1.6em}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries\color{ink}Computing the parity of $\pi(x)$ in $O(x^{3/7}\log x)$\\[6pt]
operations, with values up to $10^{32}$\par}
\vspace{11pt}
{\large Giovanni \Surname\par}
\vspace{4pt}
{\small December 2026}
\end{center}
\begin{abstract}
We give an elementary deterministic algorithm that computes the parity of the number of primes up to $x$ in $O(x^{3/7}\log x)$ arithmetic operations using $O(x^{1/5})$ words. The algorithm evaluates the exact sum of $2^{\omega(m)}$ for $m\le x$. We split a M\"obius sum at $x^{2/7}$, evaluate the first part by counting lattice points under hyperbolas, and sum the remainder over factor pairs, with Mertens values supplied by one pass of a sieve in blocks. We prove the required divisor-sum estimate for an explicit variant of Sladkey's subdivision. A separate CPU/GPU program uses the same decomposition with different divisor routines. It yields fourteen prime parities up to $10^{32}$. For seven we know of no published independent confirmation. We supply certificates for the short-interval counts used to check these results. The complexity bound applies only to the algorithm proved here.
\end{abstract}

\section{Introduction}
The parity of a prime count gives a useful check on an independent computation of that count. The parity reduction used here goes back at least to Lifchitz \cite{lif}: his 1998 paper contains the two identities on which everything below rests, \eqref{basic} and \eqref{parity}, and he used them to tabulate parities far beyond the range of exact counts. Staple \cite{staple} used such comparisons in prime counting. The key observation is that $2^{\omega(m)}$ is divisible by four as soon as $m$ has two distinct prime factors. Thus a sum over all integers retains just enough information modulo four to count prime powers modulo two.

Write $\pi(x)$ for the number of primes up to $x$, $\omega(m)$ for the number of distinct prime factors of $m$, and $\tau(m)$ for its number of positive divisors. Put
\[
 T(x)=\sum_{m\le x}2^{\omega(m)},\qquad
 D(N)=\sum_{m\le N}\tau(m)=\#\{(a,b)\in\Z_{>0}^2:ab\le N\}.
\]
\begin{theorem}\label{main}
For every positive integer $x$, one can compute $T(x)$ exactly and $\pi(x)\bmod 2$ deterministically in $O(x^{3/7}\log(2x))$ arithmetic operations using $O(x^{1/5})$ words.
\end{theorem}
\begin{theorem}\label{divisor}
For integers $N\ge1$, one can compute $D(N)$ deterministically in $O(N^{1/3}\log(2N))$ arithmetic operations using $O(\log(2N))$ words.
\end{theorem}

A word holds $O(\log(2x))$ bits for input $x$, and similarly for $N$. We count additions, subtractions, multiplications, integer divisions, integer square roots, comparisons and table accesses on words. Bounds are asymptotic. We put $D(0)=0$.

\topic{Related work}
Croot \cite{croot} sketched how to compute $\pi(x)\bmod 2$ by fast divisor summation. Taking exponent $1/3$ for $D$ gives $5/11$ in his formula. Tao, Croot and Helfgott \cite{polymath} use \eqref{basic} for short intervals and sketch an $N^{1/3+o(1)}$ algorithm for $D(N)$. Lelechenko \cite[Theorem 5 and Example 13]{lele} gives the general identity behind \eqref{tail} and obtains $O(x^{7/15+\varepsilon})$ for $T(x)$. Pawlewicz \cite{paw} computes Mertens values in blocks with $\tilde O(n^{1/5})$ space.

Sladkey \cite{slad} states time $O(N^{1/3})$ and space $O(\log N)$ for $D(N)$. He cites a manuscript on prime parity by T.~Oliveira e Silva, then in preparation; to our knowledge it has not appeared. Zhu \cite[Sections 4.5--4.7]{zhu} proves $O(N^{1/3}\log^3 N)$ for a related Stern--Brocot subdivision and reports that a bound with a single logarithm is said to hold, without having found a proof.

For our oriented variant, Lemma~\ref{bands} counts pairs of denominators in each slope band and gives the single logarithm in Theorem~\ref{divisor}. An $N^{1/3+o(1)}$ divisor algorithm combined with Pawlewicz's method already gives $x^{3/7+o(1)}$ for $T(x)$ (Remark~\ref{transfer}). We make no priority claim for the exponent. Our contribution is an explicit elementary algorithm with a proof of the simultaneous time and space bounds in Theorem~\ref{main}.

Recent preprints by Tulsyan \cite{tpar} on parity and Ni \cite{ni} on exact prime counting report $x^{o(1)}$ algorithms. Both use recently announced subexponential counting methods and report formal verification in Lean. Tulsyan describes the underlying claims as under review. We have not independently verified these proofs. The computations in Section~\ref{large} use a separate program with the same decomposition but different divisor routines. Theorem~\ref{main} gives no time bound for that program.
\section{The reduction to divisor sums}\label{reduce}
\topic{Prime powers}
Let $\mu$ be the M\"obius function and let $\Pi(x)$ count the distinct prime powers $p^k\le x$, $k\ge1$, with weight one. Then
\begin{equation}\label{basic}
  2^{\omega(m)}=\sum_{d^2\mid m}\mu(d)\tau(m/d^2),\qquad
  T(x)=\sum_{d\le\sqrt x}\mu(d)D(\fl{x/d^2}).
\end{equation}
Both sides of the first identity are multiplicative and take the value one at $m=1$. At $p^e$, $e\ge2$, the right side is $(e+1)-(e-1)=2$, and at $p$ it is also two. Summing proves the second identity.

Only $1$ and prime powers contribute modulo four, so $T(x)\equiv1+2\Pi(x)\pmod4$. Since $\Pi(x)=\sum_{k\le\log_2 x}\pi(\fl{x^{1/k}})$, inversion gives
\begin{equation}\label{parity}
 \pi(x)\equiv\sum_{k\le\log_2 x}\mu(k)\,\frac{T(\fl{x^{1/k}})-1}{2}\pmod2.
\end{equation}
Indeed, iterating the integer roots of orders $k,j$ gives the integer root of order $kj$, so the right side of the exact inversion $\pi(x)=\sum_k\mu(k)\Pi(\fl{x^{1/k}})$ is a combination of the $\pi(\fl{x^{1/m}})$; the pair $(k,j)$ occurs exactly when $2^{kj}\le x$, so for $m\le\log_2x$ every divisor $k$ of $m$ occurs, and $\sum_{k\mid m}\mu(k)=[m=1]$. Reducing modulo two and using $\Pi(y)\equiv(T(y)-1)/2$ gives \eqref{parity}. The second identity in \eqref{basic} is formula~(17) of \cite{lif}, and \eqref{parity} is his formula~(21). All terms with $k\ge2$ together take $O(x^{3/14}\log^2 x)$ operations under the stated bound for $T$. Successive calls reuse their workspace. If $b$ is the bit length of $x$, binary search up to $2^{\cl{b/k}}$ uses $O(b)$ operations per root even with $k$ multiplications per trial. Trial powers have $O(b)$ bits. Fixed rational powers are handled similarly.

\topic{The threshold}
For $1\le z\le\sqrt x$ integral, write
\[
 M(t)=\sum_{d\le t}\mu(d),\qquad t_u=\fl{\sqrt{x/u}},\qquad U=\fl{x/(z+1)^2}.
\]
Interchanging the sums for $d>z$ in \eqref{basic} gives
\begin{equation}\label{tail}
 T(x)=\sum_{d\le z}\mu(d)D(\fl{x/d^2})
      +\sum_{u\le U}\tau(u)\bigl(M(t_u)-M(z)\bigr).
\end{equation}
Indeed, for each $u$ the inner sum over $z<d\le t_u$ is nonempty exactly when $u\le U$. Its value is $M(t_u)-M(z)$.

\topic{A sum over pairs}
Each $u$ occurs once for every ordered factorisation $u=ab$. Thus the second term of \eqref{tail} is simply
\begin{equation}\label{pairs}
 \sum_{a=1}^U\sum_{b=1}^{\fl{U/a}}\bigl(M(t_{ab})-M(z)\bigr).
\end{equation}
The empty sum costs constant time. Otherwise the number of pairs is at most $U(1+\ln U)$. No table of divisor counts is needed.

By Theorem~\ref{divisor}, the first term of \eqref{tail} costs at most
\[
 O\left(x^{1/3}\log(2x)\sum_{d\le z}d^{-2/3}\right)
   =O\left(x^{1/3}z^{1/3}\log(2x)\right).
\]
Balancing $x^{1/3}z^{1/3}$ with $x/z^2$ gives $z=\fl{x^{2/7}}$. Then $U<x^{3/7}$. It remains to supply the Mertens values in \eqref{pairs}.

\begin{example}
At $x=100$ one has $z=3$, $U=6$ and $M(3)=-1$. The first sum is $D(100)-D(25)-D(11)=482-87-29=366$. For $u=1,\ldots,6$, the values of $M(t_u)-M(3)$ are $0,-1,-1,-1,0,0$. With multiplicities $\tau(u)$ they contribute $-7$. Thus $T(100)=359$. In \eqref{parity}, the nonzero M\"obius coefficients occur at $k=1,2,3,5,6$. The corresponding $T$ values are $359,23,7,3,3$, giving odd parity, as expected from $\pi(100)=25$.
\end{example}

\section{Mertens values in blocks}\label{tables}
In this section $z=\fl{x^{2/7}}$, except in Remark~\ref{transfer}, and $U=\fl{x/(z+1)^2}$ throughout. Set $L=\fl{x^{2/5}}$ and $I=\fl{x/(L+1)^2}$. Then $t_n>L$ holds exactly for $1\le n\le I$, and $I<x^{1/5}$. Since $z\le L$ we have $I\le U$. The sum \eqref{pairs} needs $M(z)$, the values $M(t_u)$ with $I<u\le U$, all of which have $t_u\le L$, and the values $M(t_n)$ for $1\le n\le I$, which an array $A$ will hold at the end. A table of $M$ through $L$ would supply the first two and, by a recurrence, the third, but it occupies $\Theta(x^{2/5})$ words. We instead pass once through $1,\ldots,L$ in blocks and keep one block at a time. This is how Pawlewicz \cite[Section 4]{paw} reduces the memory of his method for counting squarefree numbers, which rests on the same recurrence and the same nesting of quotients, \eqref{quot} below; tabulating $M$ by blocks goes back at least to Del\'eglise and Rivat \cite{dr}. Pawlewicz adds auxiliary structures to update his values block by block. Our step (iv) simply scans every $n$ in every block, which is affordable here.

\topic{The sweep}
Put $h=\fl{\sqrt L}+1$. The blocks are the intervals $[l,r]$ with $l=1,1+h,1+2h,\ldots\le L$ and $r=\min(L,l+h-1)$. Beforehand, list the primes up to $\fl{\sqrt L}$ with an ordinary sieve, and for $1\le n\le I$ store
\[
 t_n,\qquad s_n=\fl{\sqrt{t_n}},\qquad K_n=\fl{\sqrt{I/n}},\qquad A[n]=1.
\]
Set $\Sigma_1=\Sigma_2=0$ and $M(0)=0$. Treat the blocks in increasing order, with the following four steps for each.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \emph{Sieve.} Start with $\rho(m)=m$ and $\mu(m)=1$ for $l\le m\le r$. For each listed prime $p$ with $p^2\le r$ and each multiple $m$ of $p$ in the block, replace $\rho(m)$ by $\rho(m)/p$ and reverse the sign of $\mu(m)$; if $p$ still divides $\rho(m)$, set $\mu(m)=0$. At the end reverse the sign of $\mu(m)$ wherever $\rho(m)>1$. Form $M(l),\ldots,M(r)$ by prefix sums from $M(l-1)$, and keep $M(r)$ for the next block.
 \item \emph{Small divisors.} For each $d\le z$ in the block with $\mu(d)\ne0$, add $\mu(d)D(\fl{x/d^2})$ to $\Sigma_1$, using Theorem~\ref{divisor}. If $l\le z\le r$, record $M(z)$.
 \item \emph{Pairs.} If $r>z$, put $u_1=\max(I,\fl{x/(r+1)^2})+1$ and $u_2=\min(U,\fl{x/l^2})$. For each $1\le a\le\fl{\sqrt{u_2}}$ and each $b$ with $\max(a,\cl{u_1/a})\le b\le\fl{u_2/a}$, add $M(t_{ab})$ to $\Sigma_2$ once if $a=b$ and twice otherwise.
 \item \emph{Accumulators.} For each $1\le n\le I$, with $t=t_n$, subtract from $A[n]$ the two sums
 \begin{equation}\label{acc}
  \sum_{q=l}^{\min(r,s_n)}M(q)\bigl(\fl{t/q}-\fl{t/(q+1)}\bigr),
  \qquad
  \sum_{k=\max(K_n,\fl{t/(r+1)})+1}^{\min(\fl{t/l},\,\fl{t/(s_n+1)})}M(\fl{t/k}).
 \end{equation}
\end{enumerate}
After the last block, for $n=I,I-1,\ldots,1$ in this order subtract $A[nk^2]$ from $A[n]$ for each $2\le k\le K_n$. Then add $A[ab]$ to $\Sigma_2$ for every pair with $a\le b$ and $ab\le I$, once if $a=b$ and twice otherwise. Return $\Sigma_1+\Sigma_2-M(z)D(U)$. The proof of correctness below does not use the value of $h$; the block length matters only for the cost.

\begin{lemma}\label{tab}
The sweep returns $T(x)$. Given Theorem~\ref{divisor}, it uses $O(x^{3/7}\log(2x))$ operations and $O(x^{1/5})$ words.
\end{lemma}
\begin{proof}
\emph{The sieve.} In step (i) every prime factor $p\le\sqrt r$ of $m$ is met once. If $m$ is not squarefree, either such a $p$ has $p^2\mid m$ and sets $\mu(m)=0$, or $m$ is divisible by the square of a prime exceeding $\sqrt r$, which is impossible for $m\le r$. If $m$ is squarefree, $\rho(m)$ ends as the product of its prime factors exceeding $\sqrt r$. There is at most one, and the final reversal accounts for it. All primes needed are at most $\sqrt L$, so step (i) produces $\mu$ and $M$ on the block.

\emph{The pairs.} By \eqref{tail} and \eqref{pairs} we must show that $\Sigma_2$ ends as $\sum_{u\le U}\tau(u)M(t_u)$; the term $M(z)D(U)$ then removes $M(z)\sum_{u\le U}\tau(u)$, and $\Sigma_1$ is the first sum of \eqref{tail} because the blocks cover $[1,z]$. For integers $u\ge1$ and $1\le l\le r$,
\[
 l\le t_u\le r\iff \fl{x/(r+1)^2}<u\le\fl{x/l^2}.
\]
If $u\le U$ then $t_u\ge z+1$, and $t_u\le L$ exactly when $u>I$. Hence the intervals $[u_1,u_2]$ of the blocks with $r>z$ are disjoint with union $\{I+1,\ldots,U\}$. Step (iii) runs through the factorisations $u=ab$ with $a\le b$ of every $u$ in $[u_1,u_2]$, and the weights restore the ordered ones. Each $M(t_{ab})$ it needs lies in the current block. The pairs with $ab\le I$ are added after the sweep. It remains to show that then $A[n]=M(t_n)$.

\emph{The accumulators.} Fix $n\le I$ and write $t=t_n$, $s=s_n$. Here $t>L\ge1$, so $s<t$, and $s\le\fl{x^{1/4}}\le L$. We use
\begin{equation}\label{quot}
 M(t)=1-\sum_{k=2}^{t}M(\fl{t/k}),\qquad \fl{t_n/k}=t_{nk^2}.
\end{equation}
The first identity follows by summing $\sum_{d\mid m}\mu(d)=[m=1]$ over $m\le t$, the second by taking the integer part of $\sqrt{x/n}/k$. Sort the indices $2\le k\le t$ by $q=\fl{t/k}$, so that $1\le q<t$.
\begin{itemize}
 \item $q>L$. By the second identity this means $nk^2\le I$, that is $k\le K_n$, and then $M(q)=M(t_{nk^2})$.
 \item $s<q\le L$. This means $K_n<k\le\fl{t/(s+1)}$. For a block $[l,r]$, the quotient $q$ lies in it exactly when $\fl{t/(r+1)}<k\le\fl{t/l}$. These are the indices of the second sum in \eqref{acc}.
 \item $q\le s$. Exactly $\fl{t/q}-\fl{t/(q+1)}$ indices have quotient $q$, none of them equal to $1$ since $q<t$. This is the first sum in \eqref{acc}.
\end{itemize}
Since $\fl{t/K_n}>L\ge s$ we have $K_n\le\fl{t/(s+1)}$, so the three ranges partition $\{2,\ldots,t\}$. Each integer $1\le q\le L$ lies in one block. After the sweep therefore $A[n]=1-\sum_{K_n<k\le t}M(\fl{t/k})$, and
\[
 M(t_n)=A[n]-\sum_{2\le k\le K_n}M(t_{nk^2}).
\]
In the final loop the indices $nk^2>n$ have already been completed, so $A[n]$ becomes $M(t_n)$.

\emph{Operations.} The preparation, including the integer roots for $z$ and $L$, costs $O(\sqrt L\log(2L)+I+\log(2x))$. There are at most $L/h+1\le\sqrt L+1$ blocks. In step (i) a prime $p$ costs $O(1+h/p)$ in a block, and there are fewer than $h$ primes, so a block costs $O(h\log(2L))$ and the sieve $O(L\log(2L))=O(x^{2/5}\log(2x))$ in total. Step (ii) costs $O(x^{3/7}\log(2x))$ by Section~\ref{reduce}, the scan over $d\le z$ included. Step (iii) costs $O(1+\sqrt{u_2})$ per block for the loop on $a$, in total $O(x^{1/5}\cdot x^{3/14})=O(x^{29/70})$, and one division and one integer square root per pair; the intervals are disjoint, so there are at most $D(U)$ pairs, and $D(U)\le U(1+\ln U)$ when $U\ge1$. Step (iv) costs $O(1)$ for each block and each $n$, in total $O(\sqrt L\,I)=O(x^{2/5})$, and $O(1)$ for each term of \eqref{acc}. Over the whole sweep the index $n$ meets at most $s_n+\fl{t_n/(s_n+1)}\le2\sqrt{t_n}$ terms, and
\[
 \sum_{n\le I}\sqrt{t_n}\le x^{1/4}\sum_{n\le I}n^{-1/4}=O(x^{1/4}I^{3/4})=O(x^{2/5}).
\]
The final loop costs $O(1+I)$, since $\sum_{n\le I}K_n\le\sqrt I\sum_{n\le I}n^{-1/2}\le2I$, and the last pairs cost $O(1+I\log(2+I))$. Finally $D(U)$ is one more call to Theorem~\ref{divisor} if $U\ge1$, and $D(0)=0$. Since $2/5<3/7$ the total is $O(x^{3/7}\log(2x))$.

\emph{Storage.} The preliminary sieve uses $O(\sqrt L)$ words. The list of primes has fewer than $h$ entries, the block holds $\rho$, $\mu$ and $M$ on at most $h$ integers, and there are four arrays of length $I$. The calls to Theorem~\ref{divisor} are made one at a time and reuse $O(\log(2x))$ words. The total is $O(\sqrt L+I+\log(2x))=O(x^{1/5})$. All indices and terms have polynomial size in $x$, as do the sums, since there are polynomially many terms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{divisor}]
Lemma~\ref{tab} gives $T(x)$ within the stated bounds. The terms of \eqref{parity} with $k\ge2$ are computed in the same way, one after the other in the same workspace, and Section~\ref{reduce} bounds their cost.
\end{proof}

For $1\le a\le b\le x$, subtracting the two prefix residues at $b$ and $a-1$ gives the parity on $[a,b]$ within the same bounds, with $\pi(0)=0$. This works for every interval length.

\begin{remark}\label{transfer}
Suppose an exact subroutine for $D(y)$ costs $y^{\theta+o(1)}$, with $0\le\theta<1/2$. Put $\alpha=1/(3-2\theta)$. Taking $z=\fl{x^{(1-\theta)\alpha}}$, which satisfies $1\le z\le L$ because $(1-\theta)\alpha\le1/3$, and keeping the sweep of this section gives time
$x^{\max(2/5,\alpha)+o(1)}$.
Indeed the direct terms cost $x^{\theta+o(1)}z^{1-2\theta}=x^{\alpha+o(1)}$, and the inner loops over pairs cost $(x/z^2)x^{o(1)}=x^{\alpha+o(1)}$. The loop on $a$ in step (iii) costs $O(x^{1/5}(1+\sqrt U))$, and $1/5+\alpha/2\le\max(2/5,\alpha)$. The sieve through $L$ and step (iv) cost $x^{2/5+o(1)}$. The same bound holds in expectation by linearity. The exponent $9/28$ announced by Li \cite{li} would give $14/33$ in expectation with a compatible exact subroutine. We do not use that result.
\end{remark}

\section{Geometry of the divisor algorithm}\label{geom}
Sladkey \cite{slad} cuts a hyperbolic arc at a tangent in the mediant direction. We use this idea with sums of floors, a single initial problem, and an oriented traversal. Sladkey states $O(N^{1/3})$ operations and $O(\log N)$ words (his Theorem~1). We could not reproduce the count of regions in his argument, and we prove instead the bound of Theorem~\ref{divisor}, which has an extra logarithm, for the variant below. In our runs the observed number of problems visited by this variant is consistent with growth of order $N^{1/3}\log N$ (end of Section~\ref{count}). This is also the order of the number of vertices of the convex hull of the lattice points above the hyperbola, by Alc\'antara, Blanco, Criado and Santos \cite{abcs} (upper bound) and Balog and B\'ar\'any \cite{bb}. We do not prove a lower bound.

Fix $N\ge1$ and write $H_N=\{(X,Y):XY=N,\ X>0\}$. A line $P=(a_P,b_P,c_P)$ has integral entries, $a_P\ge1$, $b_P\ge0$, $\gcd(a_P,b_P)=1$. Set
\[
 G_P=a_P X+b_P Y,\qquad X_P=\sqrt{Nb_P/a_P}.
\]
For $b_P>0$, $T_P=(X_P,N/X_P)$ minimises $G_P$ on $H_N$. For $b_P=0$ we use $X_P=0$ as an open endpoint. The function $a_P X+b_P N/X$ decreases strictly before $X_P$ and increases strictly after it.

\noindent
For $P,Q$ with $a_Pb_Q-a_Qb_P=\pm1$ the affine coordinates
\[
 t=G_P-c_P,\qquad s=G_Q-c_Q
\]
give a bijection of $\Z^2$. Follow the arc of $H_N$ from $X_P$ towards $X_Q$, including both finite tangencies. Then $t$ increases strictly and $s$ decreases strictly. Thus $s=f(t)$ for a continuous strictly decreasing function on an interval $J$. Swapping $P,Q$ gives its inverse $g$. Write $R$ for the direction $(a_P+a_Q,b_P+b_Q)$ and $k=a_Pb_Q+a_Qb_P$. Both $(P,R)$ and $(Q,R)$ have determinant of absolute value one, and $X_R$ lies strictly between $X_P$ and $X_Q$ since $b_R/a_R$ lies between the two corresponding ratios.

\begin{lemma}\label{geometry}
For $t\in J$, put $\sigma=t+c_P$. Then
\begin{align}
 f(t)&=\begin{cases}
 (k\sigma-\sqrt{\sigma^2-4a_Pb_PN})/(2a_Pb_P)-c_Q,& b_P>0,\\
 a_Q\sigma+b_QN/\sigma-c_Q,& b_P=0,
 \end{cases}\label{eval}\\
 t(T_R)&=(k+2a_Pb_P)\sqrt{N/(a_Rb_R)}-c_P.\label{cutpoint}
\end{align}
For integer $t\in J$, both $\fl{f(t)}$ and $\fl{t(T_R)}$ cost $O(1)$ exact operations, provided the operands fit in a constant number of words, as established for the traversal in Section~\ref{count}. When $b_P,b_Q>0$ the interval length satisfies
\begin{equation}\label{length}
 |J|\le\frac{\sqrt N}{4a_Qb_Q\sqrt{a_Pb_P}}.
\end{equation}
\end{lemma}
\begin{proof}
For $b_P>0$ put $\rho=\sqrt{\sigma^2-4a_Pb_PN}$. The intersections of $G_P=\sigma$ with $H_N$ have abscissas $(\sigma\pm\rho)/(2a_P)$. Substitution and the determinant condition give the two values $(k\sigma\pm\rho)/(2a_Pb_P)$ for $G_Q$. At $\rho=0$ these agree. Otherwise the abscissas straddle $X_P$ because their product is $X_P^2$. From the intersection outside the arc to the one on it we move towards $X_Q$ without passing it, so the smaller value applies. For $b_P=0$ we have $a_P=1$ and $X=\sigma$. Substitution of $T_R$ gives \eqref{cutpoint}.

For integral $t$ replace $\rho$ by $\cl{\rho}$ before taking the integer quotient in \eqref{eval}. This works because the numerator's other term and the denominator are integers. To round \eqref{cutpoint} down, take the integer square root of
$\fl{(k+2a_Pb_P)^2N/(a_Rb_R)}$ and subtract $c_P$. The ceiling of an integer radicand's square root requires only an additional square test.

Finally, for $(X,Y)=T_Q$ one has
\[
 |J|=G_P(T_Q)-2\sqrt{a_Pb_PN}
 =\frac{(a_P X-b_P Y)^2}{(\sqrt{a_P X}+\sqrt{b_P Y})^2}.
\]
The numerator equals $N/(a_Qb_Q)$ by the determinant condition. The denominator is at least $4\sqrt{a_Pb_PN}$, proving \eqref{length}.
\end{proof}

\noindent
A problem $(w;P,Q)$ has integer $w\ge1$, $1,w\in J$ and $f(w)\ge0$. Its value is
\[
 S(w;P,Q)=\sum_{t=1}^w F(t),\qquad F(t)=\fl{f(t)}.
\]
It is \emph{normalised} if $F(w)=0$. Write $P^{+m}$ for $P$ with $c_P$ increased by $m$, $R_e=(a_R,b_R,c_P+c_Q+e)$, and $\Delta(w)=w(w+1)/2$.

\section{The mediant cut}\label{algorithm}
The sum $S$ counts the lattice points in columns $1,\ldots,w$ between the axis and the curve, with the axis excluded. Our aim is to remove a triangle or trapezoid from each side of a cut and count what remains in new coordinates. We choose the cut so that the new secondary coordinate decreases on both pieces, reversing the direction of traversal on the right.
\begin{lemma}\label{moves}
The following operations preserve the value up to the displayed corrections.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For an integer $0\le m\le w$, split into $(m;P,Q)$ and $(w-m;P^{+m},Q)$, omitting empty pieces. The values add.
\item If $w\le t(T_R)$, set $e=w+F(w)$. Shearing gives a normalised problem with
\[
 S(w;P,Q)=we-\Delta(w)+S(w;P,R_e).
\]
\item If normalised with $h=F(1)\ge1$, swapping gives $S(w;P,Q)=S(h;Q,P)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The pair $(P^{+m},Q)$ has the same arc, with $t$ decreased by $m$, so its function is $f(t+m)$ and the right piece is the sum of $F(t)$ over $m<t\le w$. Each nonempty piece satisfies the conditions for a problem.

(ii) On the arc of $(P,Q)$ the coordinate $t$ increases starting from $X_P$, and $T_R$ lies on that arc. Since $w\le t(T_R)$, for $1\le t\le w$ the point $(t,f(t))$ lies on the arc of $(P,R)$. Because $G_R=G_P+G_Q$, the secondary coordinate of the pair $(P,R_e)$ at that point is
\[
 (t+c_P)+(f(t)+c_Q)-(c_P+c_Q+e)=f(t)+t-e .
\]
This is therefore the function $f'$ of $(P,R_e)$ on $[1,w]$; it decreases because $G_R$ decreases along the arc from $X_P$ to $X_R$. Hence $F'(t)=F(t)+t-e$ for integral $t$, term by term, and summing over $t$ gives the correction $we-\Delta(w)$. Finally $f'(w)=f(w)-F(w)\in[0,1)$, so the new problem is normalised.

(iii) The value counts the integer points with $1\le t\le w$ and $1\le s\le f(t)$. Count them by rows. Such a point has $s\le f(1)$, so $s\le h$. For an integer $s$ with $1\le s\le h$ we have $f(w)<s\le f(1)$, so the real $t\in[1,w]$ with $f(t)\ge s$ form the interval $[1,g(s)]$ with $g(s)<w$, and row $s$ has $\fl{g(s)}$ points. Since $g$ is the function of the pair $(Q,P)$, this is $S(h;Q,P)$. The conditions for a problem hold: $1$ and $h$ lie between $f(w)$ and $f(1)$, and $g(h)\ge1$.
\end{proof}

\topic{Initialisation}
Let $s_0=\fl{\sqrt N}$, $x_0=\min(\cl{(2N)^{1/3}},s_0)$, $c=x_0-1$, $q_0=s_0+\fl{N/s_0}$ and $w_0=s_0-c$. Start with the problem
$(w_0;(1,0,c),(1,1,q_0))$. Here $t=X-c$ and $f(t)=X+N/X-q_0$ for $X\le\sqrt N$, so the root is normalised. Initialise an accumulator $A$ to
\[
 A_0=\sum_{X=1}^{x_0-1}\fl{N/X}+w_0 q_0-\frac{w_0(x_0+s_0)}2.
\]
Adding the root value to $A_0$ gives $\sum_{X\le s_0}\fl{N/X}$. Thus, with $A$ the final value of the accumulator after the stack empties, return $2A-s_0^2$ by symmetry.

\topic{Traversal}
Place the root on a last-in, first-out stack. At every stage the accumulator plus the values of all problems on the stack equals the original sum over $X\le s_0$.

\noindent
Fix an integer $C\ge1$. Pop a normalised problem. If $w-1\le C$, add $\sum_{t<w,\,t\ge1}F(t)$ and finish this node. Otherwise, if $h=F(1)\le C$, add $\sum_{s=1}^h\fl{g(s)}$ and finish it. This includes $h=0$. In all other cases put $m=\min(w,\max(0,\fl{t(T_R)}))$ and use the following two rules in order.

\begin{enumerate}[leftmargin=1.6em,itemsep=3pt]
\item If $m>0$, put $e=m+F(m)$. Add $me-\Delta(m)$ and push $(m;P,R_e)$.
\item If $m<w$, put $j=F(m+1)$. If $j>0$, set $e'=j+\fl{g(j)}-m$. Add $je'-\Delta(j)$ and push
$(j;Q,R_{m+e'})$. If $j=0$ the right piece contributes zero.
\end{enumerate}
If both children exist, the second is popped first. When $m=0$ only the right rule is used, and when $m=w$ only the left rule is used. In particular $F(w+1)$ is never needed.

\topic{Why the cut works} For a nonempty right piece with $j>0$, the inverse after translation is $g(s)-m$. Since $m+1>t(T_R)$, we have $j\le f(m+1)<s(T_R)$. Thus after swapping, the shear applies with primary coordinate $s$. Its offset is $c_Q+(c_P+m)+e'$, explaining the subscript $m+e'$. The left shear applies by the choice of $m$. Lemma~\ref{moves} proves that every pushed problem is normalised and that the stated invariant holds. Termination follows in Section~\ref{count}.

\begin{example}\label{worked}
Take $N=154$ and $C=1$. Then $x_0=7$, $s_0=12$, $c=6$, $q_0=24$. The root heights are $(5,3,2,1,1,0)$. The cut is at $m=\fl{\sqrt{77}}-6=2$. The left correction is $2\cdot5-3=7$. The right piece has heights $(2,1,1,0)$ and row lengths $(3,1)$, giving $j=2$ and correction $2\cdot3-3=3$. Both children have heights $(1,0)$, so $7+1+3+1=12$, as required.
\end{example}

\begin{center}
\begin{tikzpicture}[x=0.56cm,y=0.48cm,font=\small]
\foreach \x/\h in {1/5,2/3,3/2,4/1,5/1,6/0}{
  \foreach \y in {1,...,6}{\fill[black!14] (\x,\y) circle(1.05pt);}
  \ifnum\h>0
   \foreach \y in {1,...,\h}{\fill[ink] (\x,\y) circle(1.9pt);}
  \fi
  \node[below] at (\x,0){\x};
}
\draw[->] (.45,0)--(6.7,0) node[right]{$t$};
\draw[->] (.5,0)--(.5,6.6) node[above]{$s$};
\draw[ink,domain=1:6,samples=70] plot(\x,{\x+6+154/(\x+6)-24});
\draw[sea,dashed] (2.5,0)--(2.5,6.3);
\node at (3.5,-1.45){Root};
\foreach \shift/\labeltext in {9/Left,16/Right}{
 \begin{scope}[xshift=\shift*0.56cm]
 \draw[->] (0,0)--(4.4,0);
 \draw[->] (0,0)--(0,5.7);
 \foreach \x/\h in {1/1,2/0}{
  \fill[ink] (1,1) circle(1.9pt);
  \node[below] at (\x,0){\x};
 }
 \node[anchor=west] at (.1,4.7){\labeltext\ child};
 \node[anchor=west] at (.1,3.55){$(1,0)$};
 \end{scope}
}
\node at (11,-1.45){Shear};
\node at (18,-1.45){Swap and shear};
\end{tikzpicture}

\small\textbf{Figure 1.} Filled dots contribute to the sum. The dashed line separates the two pieces. After the corrections, each child contributes one point.
\end{center}

\section{Counting the visited problems}\label{count}
\topic{Spine and bands}
Call a node \emph{split} if it is terminated by neither test, whether it then has one child or two. Problems with primary line $(1,0,c)$ form a single path, the spine. Their secondary directions are $(a,1)$ for successive $a=1,2,\ldots$ as long as a left child exists. The right child, if present, starts band $a$. All its descendants have positive denominators $b$ and slope parameters $a_P/b_P,a_Q/b_Q$ in $[a,a+1]$.

If $x_0=s_0$, the root has width one and there is no split. Otherwise $1\in J$ forces $x_0\le\sqrt{N/a}$, so $a\le N/x_0^2\le2^{-2/3}N^{1/3}$. Thus for $N\ge4$ there are at most $0.63N^{1/3}$ spine nodes in either case.

\begin{lemma}\label{bands}
In band $a$ the number of split nodes is at most $4B_a^{2/3}$, where $B_a=\sqrt N/(4Ca^{3/2})$.
\end{lemma}
\begin{proof}
The ordered denominators $(p,q)=(b_P,b_Q)$ start at $(1,1)$ and become $(p,p+q)$ or $(q,p+q)$. Hence $p\le q$. In band $a$ the slopes are at least $a$, so $a_P\ge ap$ and $a_Q\ge aq$, and therefore $a_Qb_Q\sqrt{a_Pb_P}\ge a^{3/2}pq^2$. A split needs $C<w-1\le |J|$, so \eqref{length} gives
\[
 C<\frac{\sqrt N}{4a^{3/2}pq^2},\qquad pq^2<B_a.
\]
Each pair occurs at most twice. Indeed the parent of $(u,v)$ must have ordered denominators $\min(u,v-u),\max(u,v-u)$, and the child choice is determined unless the parent has equal entries, possible only at $(1,1)$ by coprimality, since $\gcd(b_P,b_Q)$ divides the determinant $\pm1$. Every child has $q\ge2$, so $(1,1)$ occurs only at the root of the band. Thus a pair determines its path from the root except for the first step. The pairs with $p\le q$ and $pq^2<B_a$ have $p\le B_a^{1/3}$ and $q<\sqrt{B_a/p}$, so there are at most
$\sum_{p\le B_a^{1/3}}\sqrt{B_a/p}\le2B_a^{2/3}$ of them, and at most twice as many split nodes.
\end{proof}

\topic{Termination and cost}
A band contains at most one root plus twice its number of splits. This proves termination and therefore correctness by the invariant of Section~\ref{algorithm}. For $N\ge4$, summing Lemma~\ref{bands} gives the explicit bound
\begin{equation}\label{nodes}
 K_C(N)\le 1.26N^{1/3}
 +\frac{3.2}{C^{2/3}}N^{1/3}\left(1+\frac{\ln N}{3}\right)
\end{equation}
on the number of visited problems. Indeed $8/4^{2/3}<3.2$ and $\sum_{a\le0.63N^{1/3}}1/a\le1+(\ln N)/3$. Each split takes constant work, each terminal node $O(C)$ work, and $x_0-1$ initial columns are summed directly. The width estimate did not use the height test, so the upper bound also holds if that test is omitted. For fixed $C$ this gives $O(N^{1/3}\log N)$ operations.

\topic{Stack size}
During a band traversal only the current node, a possible continuation of the spine, and pending left children at right descents on the current path occupy the stack. A right descent replaces $pq$ by $q(p+q)\ge2pq$, and a left descent increases $pq$. Lemma~\ref{bands} bounds $pq$ polynomially at every split, so the stack holds $O(\log N)$ problems.

More precisely, let $(p_i,q_i)$ start the $i$th right descent in a band. Then $p_{i+1}=q_i$ and $q_{i+1}\ge p_i+q_i$. Thus $q_i\ge\phi^{i-1}$ for $\phi=(1+\sqrt5)/2$, by the Fibonacci recurrence. For $i\ge2$,
$\phi^{3i-4}\le q_{i-1}q_i^2\le\sqrt N/(4C)$. A first descent requires $\sqrt N/(4C)\ge1$. Consequently the stack contains at most
\[
 2+\max\left(0,\frac{4+\log_\phi(\sqrt N/(4C))}{3}\right)
\]
problems, each represented by seven integers.

\topic{Word size}
At a band split $q\le N^{1/4}$, and child denominators are at most twice this. The slope parameters and the spine indices therefore bound all direction coefficients by a polynomial in $N$. The arcs in a band have $X$ between $\sqrt{N/(a+1)}$ and $\sqrt{N/a}$, so both coordinates are $O(N)$. On the spine all sampled columns have $X\ge1$. Each new secondary offset is the floor of its unshifted linear form at the child's last column by normalisation. Primary offsets are inherited. Hence widths, offsets, the expressions in Lemma~\ref{geometry} and the polynomially many accumulated corrections have $O(\log(2N))$ bits. This proves Theorem~\ref{divisor}.

\topic{Reproducible checks}
For each $1\le x\le10\,000$, the accompanying \texttt{parity.py} agreed with a direct sieve for $T(x)$ and $\pi(x)\bmod 2$. At $10^5,10^6+19,10^8,2^{30}$ and $10^{10}$ the block algorithm of Section~\ref{tables} agreed with the unsplit sum \eqref{basic} using direct hyperbola summation. It also agreed with a version that keeps the full table of $M$ through $L$, for every $x\le10\,000$ and 240 seeded random inputs through $10^9$. For every $x\le3\,000$ we also ran it with the block lengths $h=1,2,3,7$ and $L$, with the same result. At $x=10^{12}$ the nominal array sizes are $1\,818$ entries for the block method, namely $\pi(\fl{\sqrt L})+3h+4(I+1)$, against $126\,444$ for the full tables, namely $2(L+1)+(I+1)$. These figures count the entries of the arrays named in the proof of Lemma~\ref{tab}. They do not measure the memory of the Python process, which also holds temporary lists.

For $C=1,2,4,10$, with and without the height test, we checked the traversal against $2\sum_{i\le\sqrt N}\fl{N/i}-\fl{\sqrt N}^2$ for every $1\le N\le10\,000$ and 150 seeded random inputs through $10^{10}$. With the height test and $C=1$ the traversal gave the following counts; the last column is the number of nodes divided by $N^{1/3}\ln N$. For $N=10^{12},10^{14},10^{16}$ the value $D(N)$ was also checked directly. The spine alone accounts for $6\,297$ nodes at $10^{12}$ and $135\,719$ at $10^{16}$, close to $0.63N^{1/3}$.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$N$ & $D(N)$ & Nodes visited & Peak stack & Ratio\\
\midrule
$10^{4}$ & $93\,668$ & $26$ & $3$ & $0.131$\\
$10^{6}$ & $13\,970\,034$ & $186$ & $5$ & $0.135$\\
$10^{8}$ & $1\,857\,511\,568$ & $1\,168$ & $7$ & $0.137$\\
$10^{10}$ & $231\,802\,823\,220$ & $7\,198$ & $8$ & $0.145$\\
$10^{12}$ & $27\,785\,452\,449\,086$ & $40\,628$ & $10$ & $0.147$\\
$10^{14}$ & $3\,239\,062\,263\,181\,054$ & $224\,899$ & $11$ & $0.150$\\
$10^{16}$ & $369\,957\,928\,177\,109\,416$ & $1\,213\,987$ & $13$ & $0.153$\\
\bottomrule
\end{tabular}
\end{center}
\section{Prime parities through \texorpdfstring{$10^{32}$}{10 to the power 32}}\label{large}
The values in Table~1 were computed with version~1.0 of a separate CPU/GPU program. The repository \cite{code} contains the run files, a timestamped hash of the unpublished source and a rewrite for readability (version~1.1). The two versions were compared at four inputs in Table~1, namely $10^{26}$, $2^{92}$, $5^{40}$ and $2^{96}$. The results agreed. The repository specifies the precision and grouping used to compare partial sums.

The program applies \eqref{tail} to odd integers with $z$ a small multiple of $x^{2/7}$. Write $m=2^j v$ with $v$ odd and put $T_{\odd}(x)=\sum_{m\le x,\ m\ {\rm odd}}2^{\omega(m)}$. Since $T_{\odd}(y)$ is odd for $y\ge1$,
\[
 T(x)=T_{\odd}(x)+2\sum_{1\le j\le\log_2 x}T_{\odd}(x/2^j)
 \equiv T_{\odd}(x)+2\fl{\log_2 x}\pmod4.
\]
For odd $m$, both $d$ and $m/d^2$ in \eqref{basic} are odd. Thus $T_{\odd}(x)=\sum_{d\le\sqrt x,\ d\ \mathrm{odd}}\mu(d)D_{\odd}(\fl{x/d^2})$, where $D_{\odd}(y)$ counts pairs of positive odd integers with product at most $y$. In \eqref{tail}, $d$ and $u$ now run over odd integers and $M$ becomes $M_{\odd}(t)=\sum_{d\le t,\ d\ \mathrm{odd}}\mu(d)$. The supplement checks three thresholds (possibly coinciding) at each $x\le1500$. With $s=\fl{\sqrt y}$,
\[
 D_{\odd}(y)=2\sum_{\substack{a\le s\\a\ {\rm odd}}}
 \left\lfloor\frac{\fl{y/a}+1}{2}\right\rfloor
 -\left\lfloor\frac{s+1}{2}\right\rfloor^2
 =D(y)-2D(\fl{y/2})+D(\fl{y/4}).
\]
The first equality counts odd partners and the second uses inclusion--exclusion.

The program uses two routines for $D_{\odd}(y)$. Neither implements Section~\ref{algorithm}. The \emph{direct routine} sums over odd $a\le\sqrt y$ in $O(\sqrt y)$ operations. For $a\ge2y^{1/3}$ a GPU kernel uses a division-free recurrence. For $a$ between about $y^{1/3}/64$ and $2y^{1/3}$ a second kernel estimates quotients in floating point and corrects them in integer arithmetic. The CPU handles smaller $a$ and initialises each block in 128-bit arithmetic. The GPU kernels use 32- or 64-bit state and return contributions modulo $2^{32}$.

The CPU \emph{walk} follows the lattice boundary with a stack of Stern--Brocot slopes. It uses 64-bit coordinates, 128-bit arithmetic and a 192-bit product comparison for the slope test. To keep the coordinates in range, it sums a strip of rows directly. The strip has width of order $\max(y^{1/3},y/2^{62})$, with the second term dominant above $2^{93}$. We do not analyse the running time of the walk.

The walk handles $d<d_*$ for a fixed or dynamically chosen cut $d_*$, subject to an upper limit on $y=\fl{x/d^2}$. The direct routine handles the other terms. In production the limit was $2^{93}$ at $x$ and $2^{91}$ at $x-r$. When $x$ exceeds the limit, the term $d=1$ alone takes $\Theta(\sqrt x)$ operations. The timings below refer only to this program. The Mertens values and $T_{\odd}$ were retained modulo $2^8$ in production and modulo $2^{32}$ in additional verification runs.

\begin{table}[ht]
\centering\small
\begin{minipage}{0.91\linewidth}
\textbf{Table 1.} Reported prime parities and certified counts $\pi(x)-\pi(x-r)$ for shifts $r$. E denotes agreement with a published exact count. L, D and N indicate agreement, disagreement and absence, respectively, in the table of Lifchitz \cite{lif} as of 15 December 2026. We know of no published independent confirmation of the seven absolute parities marked D or N.
\end{minipage}\\[6pt]
\begin{tabular}{@{}rrrrc@{}}
\toprule
$x$ & $\pi(x)\bmod 2$ & $r$ & Short count & Status\\
\midrule
$10^{26}$ & 1 & 29\,738 & 495 & E\\
$2^{92}$ & 0 & 26\,447 & 419 & E\\
$5^{40}$ & 0 & 68\,262 & 1\,034 & L\\
$2^{93}$ & 1 & 12\,621 & 207 & L\\
$2^{94}$ & 1 & 23\,534 & 365 & L\\
$2^{95}$ & 0 & 66\,681 & 988 & D\\
$3^{60}$ & 0 & 77\,108 & 1\,158 & L\\
$5^{41}$ & 1 & 30\,831 & 486 & N\\
$2^{96}$ & 1 & 95\,103 & 1\,416 & D\\
$3^{61}$ & 1 & 48\,279 & 735 & N\\
$2^{97}$ & 1 & 90\,095 & 1\,365 & N\\
$10^{30}$ & 1 & 34\,484 & 490 & L\\
$10^{31}$ & 0 & 76\,018 & 1\,055 & D\\
$10^{32}$ & 0 & 72\,158 & 1\,000 & N\\
\bottomrule
\end{tabular}
\end{table}

On an AMD EPYC 9554 with 30 threads and an NVIDIA RTX 4090, the runs at $x-r$ took $5\,162$, $16\,217$ and $54\,516$ seconds for $x=10^{30},10^{31},10^{32}$, respectively. This is consistent with growth roughly as $\sqrt x$. In a separate CPU experiment \cite{code}, the total operation count for the divisor walk, Mertens calculation and tail grew approximately as $x^{0.446}$ over $10^{18},10^{19},\ldots,10^{24}$. This empirical fit gives no complexity bound.

\topic{Checks on the reported parities}
For each row we ran the program at $x$ and $x-r$ on different machines with different parameters. We chose $r$ in $[10^4,10^5]$ using the seed $20261124$ \cite{code}. Adding the PARI/GP count for $(x-r,x]$ to the second result modulo two gave the first result in all fourteen cases. Both runs share the formula and program, so common errors can survive.

The program computes the higher-power correction from the parities of $\pi(\fl{x^{1/j}})$ for $j\ge2$ using a separate CPU routine, and similarly at $x-r$. For $2^{95}$, $2^{96}$ and $10^{31}$ the root parities were also checked against exact counts from \texttt{primecount} \cite{code}. The script \texttt{intervals.py} verifies that no $x-r$ is a perfect power and that for $2\le j\le\fl{\log_2 x}$ the integer root drops by one precisely when $x$ is a $j$th power and otherwise stays unchanged.

The results agree with published counts at $10^{26},10^{27},10^{28},10^{29}$ and $2^{92}$ \cite{staple,records}. The runs at $10^{27},10^{28},10^{29}$ used only $x$ and are omitted from Table~1. For $2^{96}$ and $10^{31}$ an additional run lifted the upper limit on $y$ for the walk at small $d$. Larger $d$ still used the direct routine. At $2^{96}$ three verification runs agreed on $T_{\odd}\equiv678\,934\,203\pmod{2^{32}}$. At $10^{31}$ the additional run gave $T_{\odd}\equiv2\,801\,735\,257\pmod{2^{32}}$. These reduce to $187$ and $89$, respectively, modulo $2^8$, in agreement with the production runs at $x$.

We informed Lifchitz of the discrepancies at $2^{95}$, $2^{96}$ and $10^{31}$. The parities for powers of $2$ and $10$ are now in OEIS sequences A219097 and A219071, respectively \cite{oeis}.

\topic{Certificates for the short counts}
The supplement verifies all $751\,359$ integers in the fourteen intervals. It proves that $11\,213$ are prime and $740\,146$ are composite. For the latter, it finds a small prime divisor or a failed Fermat congruence. For the former, \texttt{lucas.tsv} supplies $58\,784$ Lucas certificates including auxiliary primes. Starting from a sieve through $10^5$, \texttt{intervals.py} verifies each factorisation of $p-1$ into previously proved primes and checks
\[
 g^{p-1}\equiv1\pmod p,\qquad
 g^{(p-1)/q}\not\equiv1\pmod p\quad\text{for every prime }q\mid p-1.
\]
Thus $g$ has order $p-1$ modulo $p$, forcing all $p-1$ nonzero residues to be units. This proves primality. The certificates prove the differences in Table~1. At $10^{32}$, for example, the count of $1\,000$ proves that the two endpoint parities agree, but either parity is consistent with that count.

\topic{How this work was produced}
The text is primarily AI-generated. The author chose the problem, directed the work and ran the computations. Claude Fable 5.2 (Anthropic) proposed the method and drafted the proofs and most of the text, Claude Opus 5.5 (Anthropic) wrote the programs, and Astra 6.3 (OpenAI) reviewed and revised the drafts and wrote most of the supplement. The proofs were checked by separate model instances, which is not independent human review. The author follows the statements but not every proof step, and no human verification of the full proofs is claimed. The values in Table~1 rest on the program, run files and certificates in \cite{code}, not on the proofs.

\begingroup\fontsize{9}{10.8}\selectfont

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{1.1pt}
\bibitem{abcs} D. Alc\'antara, M. Blanco, F. Criado and F. Santos, \emph{On the convex hull of integer points above the hyperbola}, \arx{2501.19193}, 2025.
\bibitem{bb} A. Balog and I. B\'ar\'any, \emph{The integer hull of the set $\{(x,y)\in\mathbb R^2:xy\ge N\}$}, \arx{2602.06897}, 2026.
\bibitem{croot} E. Croot III, \href{https://ecroot.math.gatech.edu/squarerootbarrier.pdf}{\emph{Breaking the square-root barrier in the parity of the prime counting function}}, unsigned note on the author's web page, 28 August 2009.
\bibitem{dr} M. Del\'eglise and J. Rivat, \emph{Computing the summation of the M\"obius function}, Exp. Math. \textbf{5} (1996), 291--295.
\bibitem{lele} A. V. Lelechenko, \emph{Parity of the number of primes in a given interval and algorithms of the sublinear summation}, \arx{1305.1639}, 2013.
\bibitem{li} D. Li, \emph{Computing the divisor summatory function in $N^{9/28+o(1)}$}, \arx{2609.29949}, 2026.
\bibitem{lif} H. Lifchitz, \emph{Quick computation of the parity of $\Pi(x)$}, March 1998, corrected October 2001. \href{http://www.primenumbers.net/Henri/us/ParPius.htm}{Paper and tables}. Lifchitz uses $\Pi$ for the prime-counting function.
\bibitem{ni} J. Ni, \emph{Exact prime counting and deterministic prime finding in time $N^{o(1)}$}, \hx{2612.00123v1}, 2026.
\bibitem{oeis} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, sequences \href{https://oeis.org/A219071}{A219071} and \href{https://oeis.org/A219097}{A219097}.
\bibitem{paw} J. Pawlewicz, \emph{Counting square-free numbers}, \arx{1107.4890}, 2011.
\bibitem{slad} R. Sladkey, \emph{A successive approximation algorithm for computing the divisor summatory function} (draft), \arx{1206.3369}, 2012.
\bibitem{staple} D. B. Staple, \emph{The combinatorial algorithm for computing $\pi(x)$}, \arx{1503.01839}, 2015.
\bibitem{polymath} T. Tao, E. Croot III and H. Helfgott, \emph{Deterministic methods to find primes}, Math. Comp. \textbf{81} (2012), 1233--1246. Preprint by D.H.J. Polymath, \arx{1009.3956}.
\bibitem{tpar} V. Tulsyan, \emph{The parity of the prime-counting function in time $x^{o(1)}$}, \hx{2611.00116v1}, 2026.
\bibitem{records} K. Walisch and contributors, \emph{primecount}, \href{https://github.com/kimwalisch/primecount/blob/master/doc/Records.md}{records for powers of ten and powers of two}.
\bibitem{zhu} Z. Zhu, \emph{Some special problems in summing arithmetic functions} (in Chinese, title translated), \href{https://files-cdn.cnblogs.com/files/tkandi/IOI2018\%E4\%B8\%AD\%E5\%9B\%BD\%E5\%9B\%BD\%E5\%AE\%B6\%E5\%80\%99\%E9\%80\%89\%E9\%98\%9F\%E8\%AE\%BA\%E6\%96\%87\%E9\%9B\%86\%E6\%AD\%A3\%E5\%BC\%8F\%E7\%89\%88.pdf}{Papers of the Chinese IOI 2018 Candidate Team}, April 2018, 92--112.
\bibitem{code} G. \Surname, \href{https://github.com/carruv/pi-parity}{\emph{pi-parity}}, program v1.1, run files and certificates, \href{https://github.com/carruv/pi-parity/tree/81a373c295fac7454b2e3d06e1a4146051f49966}{commit \texttt{81a373c}}, 2026.
\end{thebibliography}
\end{document}